\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,graphicx,xcolor,microtype,booktabs,longtable,array,calc}
\usepackage[margin=1.02in]{geometry}
\definecolor{ink}{HTML}{174862}
\usepackage[colorlinks=true,urlcolor=ink,linkcolor=ink]{hyperref}
\usepackage{xurl}

\title{Optimal arity of exact compatibility-threshold tests for noiseless quantum codes}
\author{John Tripodo}\date{December 2026}
\begin{document}\maketitle
\begin{abstract}
We determine the least number of jointly tested binary observables per exact compatibility-threshold test needed to decide whether an arbitrary finite-dimensional quantum channel has a noiseless code of its full output dimension. For output dimension $d\ge 2$ and trusted identity ancillary dimension $a\ge 1,$ the minimum is two if $2a\ge d$ and three otherwise. The lower bound for $2a<d$ holds for unlimited adaptive queries of pairs, including arbitrary degenerate threshold paths. The upper bounds use one explicit bank with a regular radial parameter. The two-setting bank has a balanced entangled logical qubit and the three-setting bank has an irreducible saturated-projector construction. This is a resource count per joint compatibility test, not a bound on measurement shots, copies, experimental gates or tomography. Prior work of Zhang and Chen establishes the underlying compatibility/noiseless-code equivalence and a $d^2$-setting MIC construction with quadratic stability; our contribution is the sharp count in the stated oracle model. We address exact endpoints.

\end{abstract}
\section*{1. Operational model and result}

Let $N$:$M_D(C)\to M_d(C)$ be CPTP in the Schrödinger picture, $D\ge 1$ arbitrary. A full noiseless code is an isometry $J$:$\mathbb C^d\to \mathbb C^D$ such that $N(J\rho J^{\ast})=\rho $ for every state $\rho $. A trusted ancillary system has identity channel $id_a$. Binary observables are Hermitian contractions on $\mathbb C^d\otimes \mathbb C^a$; a tuple $A_i$ is compatible if positive operators $G_s,$ indexed by sign strings s, sum to I and have sign moments $A_i=\sum _s$ $s_i$ $G_s$. An exact threshold query returns the endpoint of the compatible portion of a specified radial bank after pullback through $(N\otimes id_a)^{\ast},$ using the bank’s original physical parameter interval. The endpoint is determined by the entire Boolean compatibility response function on that bank, but is not generally recoverable by finitely many Boolean queries. We count the maximum number of observables in a joint query, not queries, numerical precision, or physical uses of the channel. For the upper bounds one exact threshold of a fixed bank is allowed. No access to raw channel probabilities is assumed; the constructive recovery map can separately require the channel description.

\textbf{Theorem A (exact-threshold oracle; kernel-checked statement).} The minimum arity is 0 for $d=1$; for $d\ge 2$ it is 2 when $d\le 2a$ and 3 when $d>2a$.

If $d=1$ every nonzero-input channel has a full code. Single observables are always compatible. For $d\ge 2$ channels of the same sufficiently large input dimension with and without a full code exist, so arity one cannot decide. It remains to give the sharp pair obstruction and matching constructions.

A full code preserves compatibility in both directions: positive parents pull back through a unital CP map; conversely compress a pulled-back parent through $J\otimes I_a$. Thus full codes preserve every threshold.

\textbf{Why exact threshold access matters.} The exact endpoint and the entire Boolean response function determine one another on the fixed radial window. This is a statement about information, not a finite algorithm for recovering a real endpoint. In the gapless Boolean-query model, no deterministic procedure can give a finite accepting transcript on the identity while rejecting every noncode channel, even if each adaptive query can choose its own finite arity and trusted ancilla. Compare the identity in dimension $d\ge 2$ with arbitrarily small nontrivial mixtures of identity and a diagonal phase reflection. These physical channels have no full code. Compatible tuples remain compatible by pulling back their joint measurement; incompatible tuples remain incompatible sufficiently near identity since the joint-measurement body is compact. Thus every finite accepting path on identity also occurs on some noncode channel. For arbitrary randomized policies the probability of \textbf{finite acceptance} at identity is bounded by the liminf along this noise sequence: on each random tape a finite accepting path persists eventually. Hence even allowing nontermination does not give a uniform bounded-error gap in these acceptance probabilities. This is a limitation of Boolean oracle access, not of tomography or of channel testing with a distance promise. In contrast, if a bank has threshold either 1 or at least $1+\delta ,$ with $1+\delta /2$ physically valid, a single Boolean query at $1+\delta /2$ suffices. This distinction is independent of the optimal-arity lower bound below.

For clarity, the dual convention used below is as follows. The sign matrices
\(D+\sum_i s_i H_i\) must all be positive semidefinite. Every parent then satisfies
\[
 \operatorname{Tr}D+\sum_i\operatorname{Tr}(H_i A_i)
 =\sum_s \operatorname{Tr}\big[(D+\sum_i s_i H_i)G_s\big]\ge0.
\]
Conversely, separating a tuple from the compact convex set of achievable moments and dualizing the maximization over parents gives such a witness with negative pairing. Strong duality holds since the uniform parent is strictly positive. At a boundary point a supporting hyperplane gives zero pairing. A nonzero witness has positive trace on its constant term by averaging over signs. The origin is interior since sufficiently small tuples have parents \(2^{-k}(I+\sum_i s_i A_i)\).

\section*{2. Lower bound: one fixed channel defeats every binary-pair query}

We first recall the two-observable compression fact, using the standard CHSH/Jordan argument (Wolf, Pérez-García and Fernández, PRL 103, 230402 (2009), arXiv:0905.2998). If a pair $A_1,A_2$ is incompatible, separation of the compact compatible body and SDP duality yield a feasible dual $H_0+sH_1+tH_2\ge 0$ for all signs with Tr $H_0+Tr$ $H_1$ $A_1+Tr$ $H_2$ $A_2<0$. The uniform parent is strictly feasible; the dual support minimization has a sufficiently large scalar constant strictly feasible. Normalize on supp $H_0$ $(H_i$ vanish on its kernel), and put $U=H_0^{-1/2}(H_1+H_2)H_0^{-1/2},$ $W=H_0^{-1/2}(H_1-H_2)H_0^{-1/2}$. Both are Hermitian contractions. Each is a finite convex mixture of symmetries by its spectral decomposition. For each pair of constituent symmetries, Jordan's lemma gives common blocks of dimension at most two. Split the constant identity and the half-sum/half-difference coefficients on these blocks, then undo the common congruence by $H_0^{1/2}$. The original negative witness is a sum of feasible witnesses supported on subspaces of dimension at most two, so at least one compression is incompatible. Conversely compatibility survives compression.

Suppose $2a<d$. Put $r=2a+1,$ $E=\mathbb C^r,$ and $\omega =r^{-1/2}\sum _{j=1}^r$ $|j>\otimes |j>$ in $\mathbb C^d\otimes E$. Let $V$:$\mathbb C^{dr-1}\to \omega ^\perp $ be an isometric identification; $N$ is the partial trace of $V\rho V^{\ast}$. No full code exists. Indeed any isometric Stinespring dilation of the identity is $I\otimes e,$ as its Kraus operators are scalar multiples of the identity (rank-one Choi matrix). If $\mathbb C^d\otimes e\subset \omega ^\perp ,$ evaluating against the first $r$ basis vectors forces $e=0$. This contradicts normalization.

For every subspace $S\subset \mathbb C^d\otimes \mathbb C^a$ of dimension $\le 2,$ its basis has at most 2a system coefficient vectors in a fixed ancillary basis. The equations that their tensor products with $e$ be orthogonal to $\omega $ are at most 2a homogeneous complex linear equations in $r=2a+1$ unknowns. By rank-nullity, a unit solution $e$ exists. Therefore $S\otimes e,$ with factors reordered, is contained in $ran(V\otimes I_a)$; compression through the corresponding isometry transmits every state on $S$ noiselessly. Applying the two-observable compression fact shows $N\otimes id_a$ preserves every pair's compatibility in both directions, at once.

A different channel of input dimension dr-1, acting identically on a d-dimensional summand and replacing the complementary summand by a fixed state, has a full code. It returns exactly the same answers to every pairwise query. No adaptive choice, repeated pair query, or nonlinear decoding of such answers can distinguish the two channels. This is a universal pair-oracle obstruction, not an unrestricted channel-query lower bound.

\section*{3. The three-setting upper bound without ancilla}

We give an explicit exact bank, then use a short exact intertwiner argument. Write $d=2m$ or $2m+1,$ $d\ge 2$. On ordered pairs $(+j,-j),$ set $u_j=1/2+j/(10m),$ $c_j=(1-u_j^2 )/(1+u_j^2 ),$ $h_j=2u_j/(1+u_j^2 )$. Define real symmetric involutions

$Y_j=[[c_j,h_j],[h_j,-c_j]],$  $Z_j=[[c_j,-h_j],[-h_j,-c_j]]$.

In odd dimension add coordinate $o$ with $Y_o=1,Z_o=-1$. $D_0=Y+Z$ has distinct diagonal values $\pm 2c_j$ and, if odd, 0. Start $W_0$ diagonal with -1 on $+j$ and $+1$ on -j. On disjoint pairs $(+j,-(j+1)),$ $j<m,$ conjugate diag(-1,1) by the rational rotation with cosine 255/257 and sine 32/257. Call the resulting operator $W$ on the even coordinates. There $\Vert D_0+W_0\Vert \le 1/5$ and $\Vert W-W_0\Vert \le 64/257<1/4$. Thus $X=Y+Z+W$ is strictly contractive there.

In odd dimension replace $W$ on the untouched pair $(+m,o)$ as follows. Set $S_0=diag(2-2c_m,2),$ $v=(1,1)^T,$ $C=S_0vv^TS_0/(v^TS_0v),$ $B=S_0-C$. Both $C$ and $B$ are positive rank one, have distinct kernels, and have traces strictly between 0 and 2. Put $W=C-I$ and $X=I-B$ there. Thus $W$ and $X$ are contractions whose saturated eigenspaces jointly span that pair; elsewhere $W$ is a symmetry. The joint saturated projectors $P_W+P_X$ are positive definite. The commutant of Y,Z,W is scalar: commuting with $D_0$ makes a matrix diagonal; the nonzero $Y$ block links and rotated $W$ links join the whole coordinate path, including $o$ when odd. These claims use only the rational construction, not a MIC or rank-classification theorem.

Define $B_1=(Y+Z)/2,B_2=(Y+W)/2,B_3=(Z+W)/2$. Their eight signed sums are $\pm Y,\pm Z,\pm W,\pm X$. For sign string $s$ let $P_s$ project onto $\ker(I+\sum $ $s_iB_i)$. Put $S=\sum $ $P_s,$ $G_s=S^{-1/2}P_sS^{-1/2},$ $A_i=\sum $ $s_i$ $G_s$. The $Y$ and $Z$ opposite-sign projections each sum to I, hence $S\ge 2I$. This is a compatible parent. Its dual tuple $(S,S^{1/2}B_iS^{1/2})$ has zero pairing against A. Consequently tA is incompatible for all physically valid $t>1$ and compatible for $t\in [0,1]$. There is an interval $t>1$ of physical validity: an eigenvalue $\pm 1$ of $A_i$ would give a nonzero vector in the kernels of all opposite-sign $P_s$. The opposite-sign Y,Z projectors then force a common eigenvector of Y,Z. No even block admits one; the sole possible odd coordinate $o$ is excluded by the following nonzero o-components. The labels $-Y=(--+),$ $Z=(+-+),$ $W=(-++),$ $-X=(---)$ supply both signs in each coordinate. Thus each $\Vert A_i\Vert <1$.

Assume the threshold after $N^{\ast}$ is also 1. At this boundary let $(D,H_i)$ be a nonzero feasible supporting dual normalized by Tr $D=1$. Every $H_i$ is supported on supp $D$; each normalized signed sum $T_L$ corresponding to $L=Y,Z,W,X$ is a Hermitian contraction and $T_X=T_Y+T_Z+T_W$. Put $R=(S^{-1/2}\otimes I_E)V$ $\sqrt D$, where $V$ is a Stinespring isometry for $N$. For $\lambda =\pm 1$ denote the endpoint projector of $L$ by $P_{L,\lambda }$. The dual pairing against the pulled-back parent is zero, and it equals the sum of nonnegative terms $Tr[(I-\lambda T_L)R^{\ast}(P_{L,\lambda }\otimes I)R]$. Thus every term is zero. Positivity implies $(P_{L,\lambda }\otimes I)R(I-\lambda T_L)=0$ (first factor the positive square roots and use a zero Hilbert–Schmidt norm). Define $E_L=(L\otimes I)R-RT_L$. Each endpoint projector kills $E_L$. For Y,Z all eigenvalues are saturated, so $E_Y=E_Z=0$. Since $E_X=E_Y+E_Z+E_W,$ the $W$ and $X$ endpoint projectors kill the same defect. Their sum is invertible, giving $E_W=0$. Hence $RR^{\ast}$ commutes with all $Y\otimes I,Z\otimes I,W\otimes I,$ by taking adjoints and multiplying the three exact intertwiners. Extracting matrix entries in an environment basis and using the scalar commutant, $RR^{\ast}=I_d\otimes B$ for $B\ge 0$ nonzero. The range of $R$ contains $\mathbb C^d\otimes e$ for some unit $e$. Multiplying by $S^{1/2}\otimes I$ leaves this product subspace invariant and puts it in ran $V$. This yields the full code $J=V^{\ast}(I\otimes e)$. The construction thus certifies the code with three jointly tested settings. No stability estimate was used in this exact proof.

A trusted ancillary factor can be ignored by tensoring the bank with $I_a$: compression to a fixed ancillary vector recovers the unassisted parent, so compatibility is unchanged. This supplies the upper bound whenever $2a<d$.

\section*{4. Two settings with the least adequate trusted ancilla}

Let $a\ge \operatorname{ceil}(d/2)$. Construct orthonormal vectors $\psi _0,\psi _1$ in the system-ancilla space, with $a_0=\operatorname{ceil}(d/2)$. For $d=2m$ let $\psi _0=\operatorname{sqrt}(2/d)\sum _{i=1}^m|i>|i>$ and $\psi _1=\operatorname{sqrt}(2/d)\sum _{i=1}^m|m+i>|i>$. For $d=2m+1$ add $|d>|m+1>/\operatorname{sqrt}(d)$ to $\psi _0$ and use $\psi _1=\operatorname{sqrt}(2/d)\sum _{i=1}^m|m+i>|i+1>+|d>|1>/\operatorname{sqrt}(d)$. All within-state labels are distinct, the supports are disjoint, and the two reduced system densities sum to $2I_d/d$. Thus the projection $P$ onto their span $S$ satisfies $\mathrm{Tr}_{anc}$ $P=2I_d/d$. This balanced support uses the minimum possible collective Schmidt dimension $a_0$ (two vectors have combined system span $\le 2a)$.

Let $U_1,U_2$ be Pauli X,Z on $S$ and zero outside. Set $w=1/\operatorname{sqrt}(2)$. The bank is $t$ $w$ $U_i$. Compression to $S$ and the standard Pauli witness show the exact original threshold $t=1$; the validity cap is $\sqrt{2}$. For the pulled-back contractions $A_i=(N\otimes id_a)^{\ast}(U_i),$ use $Q_{s,t}=I+w(s$ $A_1+t$ $A_2)$ and $H=I-w^2 (A_1^2 +A_2^2 )\ge 0$. Then $(Q_{s,t}^2 +H)/8$ is a positive parent at parameter 1: summing constant and sign moments proves this directly without assuming the $A_i$ commute.

For completeness here is an independent exact-case argument for the assisted converse. At equality of threshold choose normalized dual $(D,X_1,X_2)$ with $F_{s,t}=D-sX_1-tX_2\ge 0$. Its slack against the displayed parent is zero and is the sum of nonnegative terms proportional to $\sum $ Tr(Q $F$ Q) and Tr(DH). Hence $Tr(DH)=0$ and every $F_{s,t}Q_{s,t}=0$. Taking singleton Fourier coefficients gives $X_i=w$ $D$ $A_i$. Hermiticity implies $D$ commutes with each $A_i$. The equality $Tr(DH)=0$ and positivity of the defects of the squared contractions give $(I-A_i^2 )$ annihilating supp $D$ for both $i$. Write $V'$ for the Stinespring isometry $V\otimes I_a$ with system, ancilla, environment factors reordered, and $L_i=U_i\otimes I_E$. For $x\in supp$ D, equality in $\Vert A_i$ $x\Vert \le \Vert L_i$ $V'x\Vert \le \Vert x\Vert $ gives $V'x\in S\otimes E$ and $L_i$ $V'x=V'A_i$ $x$. It follows that $T=V'DV'^{\ast}$ is supported on $S\otimes E$ and commutes with $L_i$ (multiply by $D$ and take adjoints). The Pauli commutant on $S$ implies $T=P\otimes B$ with $B\ge 0$ nonzero. Its range contains $S\otimes e$ for some unit $e$. Thus every system Schmidt component of $\psi _0$ and $\psi _1$ tensored with $e$ belongs to ran $V$; the balanced marginal has full support, so $\mathbb C^d\otimes e\subset ran$ $V$. This yields a full code. The two-setting upper and universal pair lower match, proving Theorem A.

\section*{5. Relation to prior work}

Zhang and Chen, Preserving measurement incompatibility forces noiseless codes, arXiv:2610.37347v2, establish the underlying equivalence, an affine threshold path that varies one of $d^2 $ jointly tested binary observables, and a quadratic recovery guarantee. Our arity counts the number of jointly tested observables, not the number varied along the path. The pair argument uses the two-observable CHSH structure of Wolf, Pérez-García and Fernández (arXiv:0905.2998), together with Stinespring dilation and semidefinite duality. 

The proof concerns exact real endpoints. It supplies no bound on the number of experimental repetitions needed to estimate them. The upper and lower bounds have also been formalized in Lean using alternative constructions for the upper bounds.
\section*{Research process}
John Tripodo directed the research and selected the questions. AI systems contributed substantially to the mathematics, proof development, checking and writing. This manuscript has not undergone journal peer review.
\end{document}